\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Four unknowns over a regular ring and compatibility at infinitely many primes},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Four unknowns over a regular ring and compatibility at infinitely many primes}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth factorial localisation \(R=\Z[T,1/F]\)
on which one equation in four unknowns with ordinary integer
coefficients and affine input represents a computably enumerable
complete set.
A rigid punctured line forces the first coordinate to equal \(T\),
and a comparison of coefficients in two units recovers any fixed
list of integral quadratic relations.
Naming \(T\) gives a cubic in three unknowns.
Every nonzero proper quotient admits points at every input,
yet compatibility along all powers of a single irreducible
polynomial and any infinite set of rational primes recovers the
exact solution set over \(R\).
The proof reconstructs units from logarithmic derivatives
of power series and uses reduction at all good primes to handle
arbitrarily sparse sets.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Koymans and Pagano~\cite{KP22} prove undecidability for
infinite rings finitely generated over \(\Z\). We ask how
few witnesses suffice on a regular ring when the only
allowed coefficients are ordinary integers. The
Davis--Putnam--Robinson--Matiyasevich theorem~\cite{DPR,Mat}
supplies our source problem. In a different application,
Hofer~\cite{Hofer} bounds the number of terms in a polynomial
sought in an ideal. Here we bound the number of unknowns in
a single equation and fix the ring for all inputs.

The cubic of~\cite[Theorem~69.1]{Full56} uses the coordinate
\(T\) among its coefficients. We internalise this coordinate
by choosing the punctures so that every nonconstant
self-map of their complement is the identity. We also
ensure that the equation cannot have a constant solution
over the integers. This limits the comparison with Sun
and Xie~\cite{SX}, who work with integer witnesses.
Our four variables range over a ring of transcendence
degree one.

\begin{definition}
For an effective enumeration \(W_i\) of the computably
enumerable sets of nonnegative integers, put
\[
 L=\{(i+n)^2+i:i\in\mathbb N,\ n\in W_i\},\quad
 D_*=\{a\in\mathbb N:a\text{ is not a square}\}
                  \cup\{j^2:j\in L\}.
\]
Write \(R_D(I)=D[T_j,1/F(T_j):j\in I]\) for independent
indeterminates over a characteristic-zero domain \(D\),
and \(M_F(D)=\{d\in D:F(d)\in D^\times\}\).
\end{definition}

\begin{restated}{th:regular84}
One can compute a primitive squarefree \(F\in\Z[T]\) with
\(F(0)=2\), a polynomial \(C_a(t)\in\Z[a,t]\) affine in
\(a\), and a positive integer \(N\) with the following
properties. Set \(X:=F(t)x,\ Y:=1+ty\). Use the equation
\[
                 XY\big(tX+Y-C_a(t)-t^Nz\big)=1.
\]
\begin{enumerate}
\item For every \(a\in\mathbb N\), this equation has
a solution in \(t,x,y,z\in R\) exactly when \(a\in D_*\).
The ring \(R\) is a regular factorial domain smooth over
\(\Z\), with \(R\cap\Q=\Z\). Every solution has \(t=T\).
Setting \(t=T\) gives a cubic in three unknowns over \(R\).
\item For every \(D\) with \(M_F(D)=\varnothing\) and
every nonempty \(I\), the solutions over \(R_D(I)\) are
exactly the union of the images of the solutions over
\(R\) under \(T\mapsto T_j\). This includes the rings
of integers of all totally real fields as \(D\).
When \(I\) is infinite, the solutions at each affirmative
input are Zariski dense over the fraction field.
\item At every input the hypersurface is smooth over \(\Z\).
Its geometric fibres are integral rational threefolds.
There is a point over every \(\Z_p\) and over \(\mathbb R\),
but none over \(\Z\).
\item For every nonzero ideal \(\mathfrak a\) of \(R\)
and every input, there is a nonzero \(\rho\in1+\mathfrak a\)
such that \eqref{eq:regular84} has a solution with \(t=T\)
in \(R[1/\rho]\). Thus every nonzero proper quotient and
the corresponding ideal-adic completion of \(R\) admit
solutions at every input.
\end{enumerate}
\end{restated}

Our second question concerns what remains visible in
quotients of \(R\). Figure~\ref{fig:patch84} gives the
compatibility condition that suffices.

\begin{restated}{th:sparse84}
For \(R\) in Theorem~\ref{th:regular84} one can compute
a primitive irreducible polynomial \(\Phi\in\Z[T]\) of
degree greater than one with the following property.
Let \(S\) be any set of rational primes. For either
\eqref{eq:regular84} or the cubic obtained by setting
\(t=T\), ask for one solution in each quotient by
\[
                 (\Phi^n)\quad(n\ge1),\qquad
                 (p)\quad(p\in S).
\]
For every pair of listed ideals \(I,J\) require agreement
modulo \(I+J\). If \(S\) is finite, compatible solutions
exist at every input. If \(S\) is infinite, restriction
is a bijection from solutions over \(R\) to compatible
families.
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.8em,row sep=1.6em]
 R \arrow[r]\arrow[d]& R/(\Phi^n)\arrow[d]\\
 R/(p)\arrow[r]& R/(p,\Phi^n)
\end{tikzcd}
\caption{The two restrictions to the lower right must agree
for every \(n\) and each chosen \(p\). The upper right points
must also agree under truncation.}
\label{fig:patch84}
\end{figure}

For instance take \(S=\{2,3\}\). A single denominator
congruent to one modulo \(6\Phi\) is a unit in both prime
quotients and modulo every \(\Phi^n\). For an infinite
set there is a converse. We first show how integral powers
of puncture factors can be recognised in characteristic
zero. Hilbert irreducibility~\cite{CD84} and the Chebotarev
theorem~\cite{Cheb51} enter the argument. The application
to five additional equations uses their construction
in~\cite[\S\S452,455]{Full56}. The results for \(R\)
are proved here independently of that application.
\section[Four unknowns and integer coefficients on a regular ring]{An integer equation in four unknowns on a regular ring}
\label{sec:regular84}

The cubic in Theorem~69.1 of~\cite{Full56} uses the coordinate
of the punctured line in its coefficients. The equations
in Section~452 of~\cite{Full56} have integer coefficients
but use a nonnormal ring to impose conditions on successive
terms of an expansion. We give a four-variable construction
with both integer coefficients and a regular ring. It has a
limitation relevant to the integer problem. Every noninjective
specialisation of the ring admits a solution at every input.

Fix an effective enumeration \(W_i\) of the computably
enumerable subsets of \(\mathbb N\), and define
\[
 L:=\{(i+n)^2+i:i\in\mathbb N,\ n\in W_i\},\qquad
 D_*:=\{a\in\mathbb N:a\text{ is not a square}\}
                 \ \cup\ \{j^2:j\in L\}.
\]
Thus \(D_*\) is computably enumerable complete. The rule
\(a=((i+n)^2+i)^2\) reduces every \(W_i\) to it since
the integer square root of \((i+n)^2+i\) is \(i+n\).
Every infinite arithmetic progression in \(\mathbb N\)
meets \(D_*\), since the number of squares up to \(H\)
is \(O(\sqrt H)\).

\begin{definition}\label{def:point84}
For a domain \(D\) of characteristic zero, an index set \(I\)
and a nonzero \(F\in\Z[T]\), put
\[
 R_D(I):=D[T_j,1/F(T_j):j\in I].
\]
The \(T_j\) are independent indeterminates. Only finite
expressions are allowed. Write \(R:=\Z[T,1/F(T)]\)
for a single copy and \(M_F(D):=\{d\in D:F(d)\in D^\times\}\).
\end{definition}

\begin{theorem}\label{th:regular84}
One can compute a primitive squarefree \(F\in\Z[T]\) with
\(F(0)=2\), a polynomial \(C_a(t)\in\Z[a,t]\) affine in
\(a\), and a positive integer \(N\) with the following
properties. Set \(X:=F(t)x,\ Y:=1+ty\). Use the equation
\begin{equation}\label{eq:regular84}
                 XY\big(tX+Y-C_a(t)-t^Nz\big)=1.
\end{equation}
\begin{enumerate}
\item For every \(a\in\mathbb N\), this equation has
a solution in \(t,x,y,z\in R\) exactly when \(a\in D_*\).
The ring \(R\) is a regular factorial domain smooth over
\(\Z\), with \(R\cap\Q=\Z\). Every solution has \(t=T\).
Setting \(t=T\) gives a cubic in three unknowns over \(R\).
\item For every \(D\) with \(M_F(D)=\varnothing\) and
every nonempty \(I\), the solutions over \(R_D(I)\) are
exactly the union of the images of the solutions over
\(R\) under \(T\mapsto T_j\). This includes the rings
of integers of all totally real fields as \(D\).
When \(I\) is infinite, the solutions at each affirmative
input are Zariski dense over the fraction field.
\item At every input the hypersurface is smooth over \(\Z\).
Its geometric fibres are integral rational threefolds.
There is a point over every \(\Z_p\) and over \(\mathbb R\),
but none over \(\Z\).
\item For every nonzero ideal \(\mathfrak a\) of \(R\)
and every input, there is a nonzero \(\rho\in1+\mathfrak a\)
such that \eqref{eq:regular84} has a solution with \(t=T\)
in \(R[1/\rho]\). Thus every nonzero proper quotient and
the corresponding ideal-adic completion of \(R\) admit
solutions at every input.
\end{enumerate}
\end{theorem}

\begin{example}
For \(i=1,n=2\) the code is \(a=(3^2+1)^2=100\).
Taking \(a'=100+5=105\) gives a nonsquare since
\(10^2<105<11^2\). The solution at \(105\) reduces to a
solution at \(100\) modulo five, regardless of membership
of \(2\) in \(W_1\). Part (iv) additionally treats ideals
containing no nonzero integer, for example \((T^{100})\).
\end{example}

\subsection{Forcing the indeterminate}

Choose an integral symmetric bilinear map
\(\mathcal B:\Z^n\times\Z^n\longrightarrow\Z^m\)
and an affine integral vector \(b(a)\) such that
\begin{equation}\label{eq:bilinear84}
 a\in D_*\quad\Longleftrightarrow\quad
          \exists v\in\Z^n\quad \mathcal B(v,v)=b(a).
\end{equation}
Here only one entry of \(b\) need be nonconstant.
Indeed the Davis--Putnam--Robinson--Matiyasevich
theorem~\cite{DPR,Mat} gives a fixed integer polynomial
representation. Use one coordinate per gate of its arithmetic
circuit and impose \(v_0^2=1\) on an extra coordinate.
Write values as \(v_i/v_0\). Multiplication and the input
test become \(2v_0v_k-2v_iv_j=0\) and \(2v_0v_i=2a\).
Addition, constants and the zero output use the same
homogenisation. This gives symmetric integral matrices
as in Lemma~66.2 of~\cite{Full56}.

Choose \(L_0>2^{n+4}+4m+20\), and put
\[
 \begin{gathered}
 k:=8L_0,\quad N:=3k,\qquad d_i:=8(L_0+2^i)
                         \quad (1\le i\le n),\\
 D_{ij}:=d_i+d_j,\qquad
 c_l:=8(3L_0-l)\quad(1\le l\le m),\qquad
 \sigma(w):=\sum_{l=1}^m w_l T^{c_l}.
 \end{gathered}
\]
Use indices \(1,\ldots,n\) for the full vector after
renumbering. The \(d_i\) lie in \((k,5k/4)\).
The \(D_{ij}\) for \(i\le j\) are distinct by binary
expansion, including the doubles, and lie in \((2k,5k/2)\).
The \(c_l\) lie in \((5k/2,N)\). The indicated positions
are multiples of eight. Denote the standard basis by \(e_i\)
and put
\[
 h_{ij}:=T^{D_{ij}}-\sigma(\mathcal B(e_i,e_j)),\qquad
 \mathcal U:=\{0\}\cup\{T^{d_i},T^{d_i+1}:1\le i\le n\}
       \cup\{Th_{ij}:i\le j\}.
\]
For each \(u\in\mathcal U\) choose a distinct factor
\begin{equation}\label{eq:factor84}
 f_u(T)\equiv1+2u+2u^2\pmod{T^N},\qquad
 f_u\equiv1\pmod2 .
\end{equation}
The extra factor at \(u=0\) will provide freely variable
powers. Define
\begin{equation}\label{eq:coeff84}
 F(T):=(T^2+2)\prod_u f_u(T),\qquad
 C_a(T):=T+16T\sigma(b(a)).
\end{equation}
Thus the input multiplies a single monomial in \(C_a\).

\begin{lemma}\label{lem:perm84}
One may arrange that the Galois group acts as the full
symmetric group on each list of roots of the \(f_u\),
independently of the other lists and fixing the two roots
of \(T^2+2\). Over any algebraically closed field of
characteristic zero the only nonconstant
\(t\in k'[T,1/F]\) with \(F(t)\) a unit is \(T\).
\end{lemma}
\begin{proof}
We recall the construction in Lemma~69.2 of~\cite{Full56},
including the extra quadratic factor here. Take distinct
prime degrees \(p_u>N+4\) and prescribe the first \(N\)
coefficients of the monic reciprocals \(P_u(V)\) by
\eqref{eq:factor84}. Make every reciprocal Eisenstein
at two by choosing all the remaining coefficients even
and the constant two modulo four. For each \(u\) take a
separate odd prime \(\ell_u>\max p_u+2\). Modulo \(\ell_u\)
complete \(P_u\) to \(V^2 G(V)\) with \(G\) squarefree
and \(G(0)\ne0\). After fixing the leading data one can
vary the constant of \(G\), since its derivative is
nonzero and has fewer than \(\ell_u-1\) roots. Require
the constant of \(P_u\) to equal \(\ell_u\bmod\ell_u^2\).
Complete the other reciprocals to squarefree polynomials
with nonzero constant modulo this prime by the same
argument. Combine the conditions by the Chinese remainder
theorem.

At \(\ell_u\) Hensel factorisation gives a monic quadratic
factor with constant of order one and linear coefficient
divisible by \(\ell_u\). Its discriminant has order one.
All other factors, including \(T^2+2\), split in an
unramified extension. Inertia therefore supplies a
transposition fixing all other lists. Conjugate it in the
global Galois group. The graph of the resulting pairs
on this list is vertex transitive by Eisenstein, so its
components have equal size. The prime degree and existence
of an edge imply connectedness. Its transpositions generate
the required symmetric group.

Let \(\Sigma\) consist of the zeros of \(F\) and infinity.
A nonconstant \(t\) as in the lemma gives a self-map
\(\phi\) of the projective line of degree \(d\) with
\(\phi^{-1}(\Sigma)\subseteq\Sigma\). Riemann--Hurwitz
gives \(d|\Sigma|-(2d-2)\le|\Sigma|\), hence \(d=1\).
The fractional linear map permutes \(\Sigma\). It is defined
over the splitting field, being determined by the images of
infinity and the two roots of \(T^2+2\). On any one large
list every permutation of the roots outside these three
images is realised while fixing all three sources and all
three images. Such permutations commute with \(\phi\).
On the remaining list, of size at least three, a commuting
permutation of the whole set fixes each member of that list:
it preserves the unique nonsingleton orbit and the centre
of its symmetric group is trivial. Three fixed points force
\(\phi\) to be the identity.
\end{proof}

The polynomial \(F\) is primitive, since the coefficient
of \(T^2\) is one, and squarefree by construction. In
\(R_D(I)\) the intersection with \(\operatorname{Frac}D\)
is \(D\). Clear denominators and use an integral linear
combination of the coefficients of their primitive product
giving one. If \(F(t)\) is a unit, \(t\) cannot be constant
when \(M_F(D)\) is empty. Choose one indeterminate on which
\(t\) depends and extend the other coefficients to an
algebraic closure of their fraction field. The lemma gives
\(t=T_j\). This also proves that \(R\) has only the identity
endomorphism, since \(F(d)\) cannot be an integer unit for
\(d\in\Z\). Indeed \(d^2+2\) is a factor. More generally
in a totally real field every conjugate of \(d^2+2\)
is at least two for integral \(d\), so its norm excludes
a unit. Regularity, factoriality and smoothness of \(R\)
follow by localisation of the polynomial ring.

\subsection{Recovering integer exponents from two units}

\begin{lemma}\label{lem:units84}
Let \(k'\) be an algebraically closed field of characteristic
zero. Suppose \(X,Y\) are units of \(k'[T,1/F]\) with
\(Y(0)=1\) and
\begin{equation}\label{eq:read84}
             TX+Y-(XY)^{-1}\equiv C_a(T)\pmod {T^N}.
\end{equation}
Then both units are products of signed integral powers of
the whole \(f_u\). No factor from \(T^2+2\) occurs.
\end{lemma}
\begin{proof}
The constant comparison gives \(X(0)=1\). Write the units
as products of \(1-\theta T\), with exponents \(n_\theta\)
and \(m_\theta\) respectively, where \(\theta\) runs over
the reciprocal roots including the pair with
\(\theta^2=-1/2\). Write
\[
 \log X=\sum_{j\ge1} A_j T^j,\qquad
 \log Y=\sum_{j\ge1} B_j T^j,\qquad
 A_j=-\frac1j\sum_\theta n_\theta\theta^j
\]
and similarly for \(B_j\). These are formal series.
The coefficients in degrees one and two give
\[
 A_1+2B_1=0,\qquad
 A_1+A_2+2B_2+\tfrac12\big(B_1^2-(A_1+B_1)^2\big)=0 .
\]
The last parenthesis vanishes. Transpositions applied to
the first identity show that \(n_\theta+2m_\theta\)
is constant on each large list. Each such list has both
first and second power sums zero by \eqref{eq:factor84}.
Thus \(A_2+2B_2\) is rational, from the exceptional pair,
and \(A_1\) is rational as well. Applying the transpositions
again gives constancy of \(n_\theta\), and then of
\(m_\theta\), on each large list. The contribution of
the exceptional pair to \(A_1\) is a rational multiple
of \(\sqrt{-1/2}\), so it vanishes. The same holds
for \(B_1\). The two exponents in that pair agree
within each unit. Their factors are therefore
\((1+T^2/2)^r,(1+T^2/2)^s\) for integers \(r,s\).
In degrees two and three \eqref{eq:read84} now gives
\(r/2+s=0\) and \(r/2=0\). This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:regular84}, parts (i) and (ii)]
A solution forces \(F(t),X,Y\) to be units. We have proved
\(t=T_j\). Write \(T=T_j\) and extend the other constants
as above. The equation implies \eqref{eq:read84}.
By Lemma~\ref{lem:units84} we may write
\[
 X\equiv 1+2p+2p^2,\qquad Y\equiv 1+2q+2q^2
                                      \pmod {T^N},
\]
where \(p,q\) are integral linear combinations of
\(\mathcal U\). Indeed multiplication of these truncated
exponentials adds the parameters since all triple products
vanish, and negating a parameter gives the inverse.
Substitution and division by two gives
\begin{equation}\label{eq:combine84}
 (1+T)p+2q+(T-1)p^2-2pq\equiv8T\sigma(b(a))\pmod {T^N}.
\end{equation}
For each \(i\) compare the coefficients at \(d_i,d_i+1,d_i+2\).
If the terms in \(p,q\) here are
\(T^{d_i}(r+sT),T^{d_i}(u+vT)\), we obtain
\[
                 r+2u=0,\qquad r+s+2v=0,\qquad s=0 .
\]
Consequently, for \(P:=\sum_i v_iT^{d_i}\) with
\(v_i=r/2\) at the corresponding position, we have
\[
             p=2P+p',\qquad q=-(1+T)P+q',
\]
where \(p',q'\) are integral linear combinations of
\(Th_{ij}\). Terms involving \(p'\) or \(q'\) in the
quadratic part of \eqref{eq:combine84} vanish. What remains is
\begin{equation}\label{eq:high84}
   (1+T)p'+2q'+8T(P^2-\sigma(b(a)))\equiv0\pmod {T^N}.
\end{equation}
Send \(T^{D_{ij}+1}\) to \(\mathcal B(e_i,e_j)\),
\(T^{c_l+1}\) to the \(l\)-th standard basis vector in
\(\Z^m\), and all other monomials to zero. This linear map
kills \(Th_{ij}\) by definition and \(T^2 h_{ij}\) by
spacing. It gives \(8(\mathcal B(v,v)-b(a))=0\), as required.

Conversely choose any witness \(v\) in \eqref{eq:bilinear84}.
Then
\[
 P^2-\sigma(b(a))=\sum_i v_i^2 h_{ii}
                         +2\sum_{i<j}v_iv_jh_{ij}.
\]
Take \(p'=0\), \(q'=-4T(P^2-\sigma(b(a)))\).
This gives \eqref{eq:high84}, hence the required congruence.
Use the coefficients of \(p,q\) in the indicated expressions
as the exponents of the \(f_u\) to get \(X,Y\). We recover
\[
 x=\frac{X}{F(T)},\qquad y=\frac{Y-1}{T},\qquad
 z=\frac{TX+Y-C_a(T)-(XY)^{-1}}{T^N}.
\]
All three belong to \(R\). In fact for the last two
numerators we can clear denominators by products of the
\(f_u\) with constant term one. Vanishing to the given
order then gives divisibility in \(\Z[T]\) for the cleared
numerators. The same calculation applies to any solution
after Lemma~\ref{lem:units84}, so all coordinates descend
to this one copy of \(R\).

On the open set \(tF(t)\ne0\) the displayed formulas give
coordinates \(t,X,Y\) with \(X,Y\) invertible. Independent
powers of \(f_0\), the factor for \(u=0\), can multiply \(X,Y\)
without changing the congruence. At each \(t=T_j\) these
powers give a product of two infinite sets, dense in the
two-dimensional torus. For infinitely many \(j\) the
values \(T_j\) form an infinite subset of the base line,
so these sets together are dense in the open set.
Integrality of the hypersurface is proved below.
\end{proof}

\subsection{All inputs after a noninjective specialisation}

\begin{proof}[Proof of Theorem~\ref{th:regular84}, parts (iii) and (iv)]
For \(t\ne0\) in a geometric fibre the derivative of the
left side of \eqref{eq:regular84} in \(z\) is a unit.
At \(t=0\) the equation is \(2x=1\), so the derivative
in \(x\) is a unit there. This proves relative smoothness.
The open set above is a product of a punctured line and
a two-dimensional torus, since \(F\) stays nonzero as a
polynomial in every characteristic. The locus \(t=0\)
has dimension at most two, so it contains no component.
This proves geometric integrality and rationality.
At every odd prime and over \(\mathbb R\), use
\(t=0,\ x=1/2,\ y=z=0\). At two take \(t=1\), \(X=Y=1\)
and \(z=1-C_a(1)\). Here \(F(1)\) is odd.
There is no integral point by the factor \(t^2+2\).

Choose \(T^r g(T)\in\mathfrak a\) with \(r\ge0\),
\(g\in\Z[T]\), \(g(0)\ne0\), by clearing denominators.
Take \(a'\in D_*\) congruent to \(a\) modulo \(|g(0)|^N\).
Let \(X',Y'\) be the two units for a solution at \(a'\).
Work first in \(R/(T^N)\). Fix \(Y:=Y'\). Multiplication
of \eqref{eq:read84} by \(X\) gives the condition
\[
      TX^2+(Y-C_a(T))X-Y^{-1}=0 .
\]
Modulo \(T\) the solution is one and the derivative in
\(X\) is one. Successive lifting therefore gives a unique
solution \(X_*\) modulo \(T^N\). Its difference from \(X'\)
belongs to \((g)\) in this quotient. Indeed \(g(0)^N\)
belongs to \((g,T^N)\) by taking the \(N\)-th power of
\(g(0)-g(T)\). Subtract the two equations modulo \(g\):
the coefficient of \(X_*-X'\) is
\(T(X_*+X')+Y-C_a(T)\), a unit since it is one modulo \(T\).

Choose \(X\in R\) lifting \(X_*\) and congruent to \(X'\)
modulo \(g\), possible by the difference just proved.
It is a unit modulo \(T^r\) and modulo \(g\), hence modulo
\(T^r g\). For the last implication multiply the two
identities expressing one in \((X,T^r)\) and in \((X,g)\).
Choose \(D_0\in R\) with
\(\rho:=X D_0\equiv1\bmod T^r g\), taking \(D_0\ne0\).
Then \(\rho\in1+\mathfrak a\) and \(X^{-1}=D_0/\rho\)
in \(R[1/\rho]\). The lifted congruence now gives \(z\)
in that ring by the displayed recovery formula. The same
solution maps to every quotient by a power of
\(\mathfrak a\), compatibly, since \(\rho\) becomes a unit.
\end{proof}

\begin{corollary}\label{cor:collapse84}
Let \(D\) be a nonzero commutative ring with identity
in which each element is killed by some nonzero polynomial
over \(\Z\). For \eqref{eq:regular84} either all inputs
are soluble in \(D\), or none are. The former happens
exactly when \(M_F(D)\ne\varnothing\), using the same
unit condition for rings with zero divisors.
In particular this applies to every subring of every
algebraic extension of \(\Q\).
\end{corollary}
\begin{proof}
A point gives such an element \(t\). Conversely, any such
\(t\) defines a map \(R\to D\), with nonzero kernel by the
polynomial relation. Part (iv) gives a point at every input.
In fact this implication only needs a polynomial relation
for one element \(t\) with \(F(t)\) a unit.
\end{proof}

More generally, for any nonzero ideal \(\mathfrak a\)
of \(R\) the open subset of \(\operatorname{Spec}R\)
where the constructed solution is defined contains the
entire closed subset \(V(\mathfrak a)\). One can take the
product of finitely many nonzero ideals before applying
the result. It provides no simultaneous choice across all
nonzero ideals. In particular the argument gives neither
an integer witness nor a reduction to an integer equation
in three or four unrestricted variables.

\section[Compatibility across all ideals]{Compatible solutions across all nonzero ideals}
\label{sec:coherent84}

The separate lifting results in Theorems~455.1 of~\cite{Full56}
and~\ref{th:regular84} leave a question about the order of
the quantifiers. Can one choose one solution for each
nonzero ideal, compatible with reduction whenever the
ideals are nested? For the equations above, this requires
the original membership condition.

\begin{definition}\label{def:coherent84}
For a domain \(B\) which is not a field put
\[
             B^\dagger:=\varprojlim_{0\ne I\subsetneq B} B/I
\]
with transition maps given by reduction. The ideals here
include those of infinite index. A point over \(B^\dagger\)
is precisely a compatible system of points for the same
equations over these quotients, by coordinatewise operations.
Nonzero proper principal ideals are cofinal.
\end{definition}

\begin{theorem}\label{th:coherent84}
For \(R\) in Theorem~\ref{th:regular84}, the solution
sets of \eqref{eq:regular84} over \(R\) and over
\(R^\dagger\) agree at every input. The same holds for the
three-variable cubic with \(t=T\). For the five equations
over \(A\) in Theorem~455.1 of~\cite{Full56}, existence of a
point over \(A^\dagger\) is equivalent to existence over
\(A\). These equivalences hold also for each intermediate
ring between the indicated ring and its inverse limit.
\end{theorem}

\begin{example}
The quotient \(R/(T)\) is \(\Z[1/2]\), while \(R/(3)\)
is a localisation of \(\mathbb F_3[T]\). Both have infinite
cardinality. A choice of solutions in these two quotients
must already agree at \(T=0\bmod3\). For example
\(5/2\) in the first quotient and \(1+T\) in the second
agree there, since \(5\cdot2^{-1}\equiv1\bmod3\).
In the proof we compare every Taylor coefficient in this
way at infinitely many primes.
\end{example}

\subsection{A power series and its reductions}

Let \(F\in\Z[T]\) be primitive and squarefree with
\(F(0)\ne0\), and in this subsection let
\(B:=\Z[T,1/F]\). We use the same notation for
an element of \(B^\dagger\) and its images when the
quotient is clear.

\begin{lemma}\label{lem:series84}
The maps
\[
          B\longrightarrow B^\dagger
          \longrightarrow \Z[1/F(0)][[T]]
\]
are injective. The field \(\Q(T)\) is algebraically closed
in \(\operatorname{Frac}(B^\dagger)\) in the relative
sense. Every element of \(\Q(T)\) integral over
\(B^\dagger\) belongs to \(B\).
\end{lemma}
\begin{proof}
Use the components modulo \(T^n\). In this quotient
inverting \(F\) is equivalent to inverting \(F(0)\)
because their difference is nilpotent. The composite map
is the usual injective expansion. Suppose the resulting
series of an element is zero. For \(p\nmid F(0)\)
its component in \(B/pB\) has every Taylor coefficient
zero by compatibility modulo \((p,T^n)\) for every \(n\).
Expansion is injective on this rational function ring,
so the component is zero.

Now let \(g\in\Z[T]\) be primitive. The ring \(B/gB\)
is torsion-free over \(\Z\) by Gauss's lemma and
localisation. Its rationalisation is finite-dimensional
over \(\Q\). In a fixed basis the image is contained in
\(\Z[1/c]^s\) for some \(c\ne0\): clear the denominators
of the coordinates of one and of the multiplication
matrices of \(T,1/F\). The assertion includes the zero
ring. Compatibility modulo \((g,p)\) implies that the
component modulo \(g\) lies in \(p(B/gB)\) for every
\(p\nmid F(0)\), so this component vanishes.

For any prime \(p\), including those dividing \(F(0)\),
write the component modulo \(p^a\) with denominator a power
of \(F\). Choose a monic integral \(g\) of degree larger
than the numerator degree whose reduction modulo \(p\)
is irreducible and prime to \(F\). Then \(F\) is invertible
modulo \((p^a,g)\). The numerator must vanish there by the
preceding paragraph, hence modulo \(p^a\) by monic division.
Finally \((g)\cap(c)=(cg)\) in \(B\) for primitive \(g\)
and nonzero integer \(c\), by unique factorisation. This
proves vanishing on every principal quotient.

Suppose \(P/Q\) with \(P,Q\in B^\dagger,\ Q\ne0\) is
algebraic over \(\Q(T)\). Write the leading term of the
series of \(Q\) as \(bT^r\). Fix a prime \(p\nmid F(0)\)
at which \(b\) is a unit. For every ordinary integer
\(u\equiv p\bmod p^2\) with \(F(u)\ne0\), the component
\(Q(u)\) modulo \(T-u\) lies in \(\Z[1/F(u)]\) and has
order \(r\) at \(p\). Indeed compare the truncation
modulo \(T^{r+1}\) at \(T=u\bmod p^{r+1}\).
Consequently the primitive cleared minimal polynomial
of \(P/Q\) has a rational root at every such \(u\)
away from degree drops, by specialising the identity
after multiplying by a power of \(Q\). If its degree
in the last variable were greater than one, the integer
form of Hilbert irreducibility applied after the affine
substitution \(T=p+p^2Z\) would contradict this
conclusion~\cite[Corollary~2]{CD84}.

For the last claim, write the rational function as \(a/b\)
in lowest terms in the factorial ring \(B\). If \(b\)
is a nonunit, multiply a monic integral equation of
degree \(n\) by \(b^n\) and reduce modulo \(bB\).
This gives \(b\mid a^n\) in \(B\), a contradiction.
\end{proof}

\begin{lemma}\label{lem:log84}
If \(U\in\operatorname{Frac}(B^\dagger)^\times\) and both
\(U\) and \(c/U\) are integral over \(B^\dagger\) for
some nonzero integer \(c\), then \(U,c/U\in B\).
In particular \((B^\dagger)^\times=B^\times\).
\end{lemma}
\begin{proof}
Represent \(U\) as a ratio of two nonzero elements of
\(B^\dagger\). At all sufficiently large primes the two
first nonzero series coefficients survive, so the ratio
reduces to a well-defined nonzero member of \(\mathbb F_p(T)\).
The integral equations descend after clearing denominators.
As \(\mathbb F_p[T,1/F]\) is normal and \(p\nmid c\),
the reduction of \(U\) is a unit there. At \(T=0\) it
has order zero. Thus the characteristic-zero Laurent series
of \(U\) also has order zero. Reduction commutes with its
series division at these primes after removing the leading
powers of \(T\).

Write \(F=F(0)\prod_{i=1}^d(1-\theta_i T)\) over its
splitting field \(K\), with distinct nonzero \(\theta_i\).
Determine \(r_i\in K\) from the \(d\) equations
\[
       [T^{j-1}]\frac{U'}{U}
                  =-\sum_i r_i\theta_i^j\qquad(1\le j\le d).
\]
The matrix is invertible by the Vandermonde determinant.
At every sufficiently large prime and every place of \(K\)
above it, the reductions of the \(r_i\) are the exponents,
modulo \(p\), of the factors \(1-\bar\theta_i T\) in the
unit just found. This follows by logarithmic differentiation
and uniqueness of the linear solution after reduction.
In particular they lie in \(\mathbb F_p\). For each
\(\tau\in\operatorname{Gal}(K/\Q)\) there are infinitely
many unramified prime ideals with Frobenius \(\tau\), by
Chebotarev and conjugating the chosen prime above each
rational prime~\cite[Chapter~8]{Cheb51}. Thus
\(\tau r_i-r_i\) vanishes at infinitely many primes, so
\(r_i\in\Q\).

The same coefficient identities hold for every \(j>d\):
for each fixed \(j\) they hold modulo all sufficiently large
primes. Clear the denominators of the \(r_i\) by a positive
integer \(m\). The series of \(U^m\) and
\[
                U(0)^m\prod_i(1-\theta_iT)^{mr_i}
\]
have the same logarithmic derivative and the same constant
term, hence are equal in characteristic zero. Here \(U(0)\)
denotes the constant term of the series. This also handles
the empty product when \(d=0\). It proves algebraicity
over \(\Q(T)\), so Lemma~\ref{lem:series84} gives both
assertions.
\end{proof}

\subsection{Applying the unit calculation}

\begin{proof}[Proof of Theorem~\ref{th:coherent84}]
For the regular ring take \(B=R\). A solution in
\(R^\dagger\) makes \(F(t),X,Y\) units. They belong
to \(R\) by Lemma~\ref{lem:log84}. Thus \(t\) is algebraic
over \(\Q(T)\) and belongs to \(R\) by
Lemma~\ref{lem:series84}. It equals \(T\) by
Lemma~\ref{lem:perm84} and the constant obstruction.
The formulas recovering \(x,y,z\) now give rational
functions belonging to \(R^\dagger\), hence elements of
\(R\). This also proves the assertion with \(t=T\).

Next take \(A\subset B\) of Section~452 of~\cite{Full56},
using the variable \(S\) there in place of the indeterminate
in the lemmas. The two induced systems of neighbourhoods
on \(A\) agree. Indeed for \(0\ne a\in A\) we have
\(aJ^4 B\subseteq aA\), and every nonzero ideal of \(B\)
meets \(A\) by multiplication by \(J^4\). Consequently
\(A^\dagger\) embeds into \(B^\dagger\): reduce first
in \(A\) modulo the contraction of a nonzero ideal of
\(B\), and for injectivity use \(aJ^4B\) as above.
Every component in a quotient of \(B\) is represented by
an element of \(A\) for a point of \(A^\dagger\).
In particular
\[
               B\cap A^\dagger=A
\]
by reduction modulo \(J^4 B\subseteq A\).

We detail why only one recovered coordinate is needed.
On the plane cubic use \(t=Y/X\), and on the degree
thirteen equation use \(t=Y/(X+V)\). Both denominators
are nonzero modulo \(q\) by the shifts. With \(u'\)
equal to \(u_w\) or \(100\), respectively, the parameter
\(U=u'+t\) in the fraction field satisfies
\[
              U^2-(X+2u')U+(u')^2=0.
\]
It and \((u')^2/U\) are integral over \(B^\dagger\).
For the three resultants use the multiplication matrix
of \(f\) modulo \(g\) from Section~452 of~\cite{Full56}.
Its determinant vanishes and the minor of corank one
remains nonzero modulo \(q\), where the same simple
linear gcd is obtained. Thus the common root \(U\)
is in the fraction field. It is integral by the monic
\(g\), and \(u^j/U\) is integral by the constant term
of \(g\) for the plane case, or of \(g+Wf\) otherwise.
In the latter case \(g+Wf\) need not be monic. Dividing
the relation by \(U\) expresses its constant term divided by
\(U\) as a polynomial in an already integral element.
Here \(u=100\), with \(j=4\) or \(3\), respectively.
In all five cases Lemma~\ref{lem:log84} places \(U\)
and the indicated complementary divisor in \(B\).
The parameter formula makes \(X\) rational, so
\(X\in B\cap A^\dagger=A\).

For clarity, the remaining comparisons require no
specialisation of arbitrary elements of \(B^\dagger\)
to rational functions. Modulo \(q\) and two the parameter
has the same residues as in Section~452 of~\cite{Full56}.
In the resultant cases at two, if \(U\) had positive
order then \(t=U-u\) would too. The rational function
\(t^2/U=X/(1+ct)\) would have nonnegative order there.
Thus \(t^j/U\) would have positive order. It belongs to
\(B\), since it is rational and lies in \(B^\dagger\)
by the formula for \(Y\). The terms \(tV,ct^2 W\) vanish
modulo two, contradicting \(Y\equiv1\bmod2\).
This is the only order comparison involving those free
coordinates.

It follows from the same factorisation of \(U\), exponent
congruence and the first coefficient of \(X\) at \(J\)
that the scalar factor is one and \(n_0=1\). For the
cubic \(n_1=w\) and \(n_3=0\). For the resultants
\(n_1=1,\ n_3=c n_2\), by \cite[(1306)]{Full56}. These are
the first and third rows, respectively, of the quadratic
list. For the degree thirteen equation \(n_1=1,n_3=0\).
In this case reduce \(y,v,z\) modulo \(J^4B\), where
their classes have representatives in \(A\). Consequently
the residue \(z_0\) is still in \(\Z[1/(10q)]\), and all
coefficients of the second term of \(v\) are integral
outside \(S_*\). The first and third order tests of
Theorem~452.8 of~\cite{Full56} apply to these classes verbatim:
the first gives \(v_0=0\), the third gives
\(P(w,7+d_*z_0)\mid n_2\) outside \(S_*\).
Lemma~452.6 of~\cite{Full56} identifies the input. This proves
membership in all cases, and the original constructions
supply the converse.
\end{proof}

Thus the same equations have compatible solutions over
all finite-index ideals at every input, but compatibility
over all nonzero ideals is a computably enumerable complete
problem for the fixed complete input set. To see the first
assertion for \(R\), apply the maximal-ideal argument in
Corollary~455.2 of~\cite{Full56} to Theorem~\ref{th:regular84}(iv).
The second assertion concerns equations with explicitly
specified integer coefficients. It requires no effective
enumeration of the elements of the inverse limit.

\subsection{One closed point and an arbitrary infinite set of primes}

For the regular ring one can omit most of the quotients.
There is no density or congruence condition on the primes
that remain. We first prove a power series statement that
does not require them to meet every Frobenius class.

\begin{lemma}\label{lem:sparse84}
Let \(K\) be a number field, \(H\in K[Z]\) squarefree
with \(H(0)\ne0\), and \(U\in K[[Z]]\) with \(U(0)\ne0\).
Assume that outside a fixed finite set of places all
coefficients of \(U\) are integral. Suppose at infinitely
many finite places the reduction of \(U\) is the expansion
of a unit in \(\kappa[Z,1/\bar H]\), with \(\kappa\)
the residue field. Writing \(H=H(0)\prod_i(1-\theta_iZ)\),
one has
\[
                  U=U(0)\prod_i(1-\theta_iZ)^{n_i},
                  \qquad n_i\in\Z .
\]
\end{lemma}
\begin{proof}
Work in a finite Galois extension of \(\Q\) containing
\(K\) and the roots. Put \(a_j=[Z^{j-1}]U'/U\) for
\(j\ge1\). Solve \(a_j=-\sum_i r_i\theta_i^j\) for
\(1\le j\le d=\deg H\). At the indicated places outside
a finite set, the \(r_i\) reduce to the exponents of a
rational function, by the Vandermonde calculation in
Lemma~\ref{lem:log84}. For each fixed \(j>d\) the same
identity follows in characteristic zero because it holds
at infinitely many places. This includes constant \(H\),
when all the \(a_j\) vanish.

Now work at \emph{every} sufficiently large residue
characteristic \(p\), using only the integral series.
In the residue field one has \(a_{jp}=a_j^p\).
Indeed write \(U/U(0)=\prod_{l\ge1}(1-b_lZ^l)\), choosing
successive \(b_l\) by matching coefficients. Then
\(a_j=-\sum_{l\mid j}l b_l^{j/l}\), and terms with
\(p\mid l\) disappear. Substitution gives
\[
                \sum_i(r_i^p-r_i)(\theta_i^p)^j=0
                                \qquad(1\le j\le d).
\]
The matrix is invertible, so every \(r_i\) reduces into
\(\mathbb F_p\). Chebotarev as in Lemma~\ref{lem:log84}
gives \(r_i\in\Q\).

Take \(m>0\) clearing the denominators. Comparing logarithmic
derivatives and constant terms in characteristic zero gives
\[
                 (U/U(0))^m=\prod_i(1-\theta_iZ)^{mr_i}.
\]
Return to one of the given places at which the factors
remain distinct and nonconstant. Both sides reduce to
rational functions, equal by their expansions.
Their orders at \(1/\bar\theta_i\) give
\(mr_i\in m\Z\), since the left side is an \(m\)-th
power. Thus the \(r_i\) are integers. The constant term
fixes the asserted series uniquely.
\end{proof}

\begin{theorem}\label{th:sparse84}
For \(R\) in Theorem~\ref{th:regular84} one can compute
a primitive irreducible polynomial \(\Phi\in\Z[T]\) of
degree greater than one with the following property.
Let \(S\) be any set of rational primes. For either
\eqref{eq:regular84} or the cubic obtained by setting
\(t=T\), ask for one solution in each quotient by
\[
                 (\Phi^n)\quad(n\ge1),\qquad
                 (p)\quad(p\in S).
\]
For every pair of listed ideals \(I,J\) require agreement
modulo \(I+J\). If \(S\) is finite, compatible solutions
exist at every input. If \(S\) is infinite, restriction
is a bijection from solutions over \(R\) to compatible
families.
\end{theorem}
\begin{proof}
Choose \(\Phi=1+(T+c)F(T)\) with \(c\in\Z\) making it
irreducible over \(\Q\). This is possible by integral
Hilbert irreducibility~\cite[Corollary~2]{CD84}, since as a
linear polynomial in \(c\) it has coprime coefficients in
\(\Q[T]\). Search by factorisation. Modulo every prime
the polynomial is nonconstant because \(\bar F\ne0\).
In particular \(\Phi\) is primitive. Since \(F\) is a unit
modulo \(\Phi\), we have
\[
       R/(\Phi^n)=\Z[T]/(\Phi^n)
                    \ \subset\ \Q[T]/(\Phi^n).
\]
The inclusion follows by Gauss's lemma. The rational
constants in the first ring are exactly \(\Z\).
Indeed if a reduced rational number \(a/b\) belongs to
that ring, then \(b\) is a unit by Bezout, whereas every
prime divisor of \(b\) gives a nonzero quotient.

For finite \(S\) use Theorem~\ref{th:regular84}(iv)
with the ideal generated by \(\Phi\prod_{p\in S}p\).
This generator is nilpotent in each indicated quotient,
so the constructed denominator is invertible throughout.

Suppose \(S\) infinite. Fix a root \(\alpha\) of \(\Phi\)
and write \(T=\alpha+Z\). A compatible family modulo
\(\Phi^n\) gives series over \(K=\Q(\alpha)\) by this
substitution. At each level the map from
\(\Q[T]/(\Phi^n)\) to \(K[Z]/(Z^n)\) is injective,
since vanishing to order \(n\) at \(\alpha\) implies
the same at every conjugate. The series have coefficients
integral outside a fixed finite set, since they are
obtained from integral polynomial representatives and
\(\alpha\). For each sufficiently large \(p\in S\), at
any place over \(p\) the series reduce to the expansions
of the given solution in \(\mathbb F_p[T,1/F]\).
Indeed compatibility modulo \((p,\Phi^n)\) gives this
agreement through degree \(n-1\), and \(F(\alpha)\)
is a unit at all such places.

We first prove \(t=T\) when it is not prescribed.
If the series for \(t\) is constant, then the rational
function representing it modulo every sufficiently large
\(p\in S\) is constant, since expansion is injective.
At each fixed level \(n\), divide a representative over
\(\Q\) by \(\Phi^n\). The coefficients of positive
degree in the remainder vanish modulo infinitely many
primes by compatibility and division away from the leading
coefficient. They are therefore zero. The compatible
remainders thus give a single rational constant \(d\),
which must be integral by the first paragraph. As \(F(d)\)
is a unit modulo \(\Phi\), it is an integer unit. This
contradicts \(d^2+2\mid F(d)\).

For a nonconstant series the rational function for \(t\)
has nonzero derivative for all sufficiently large
\(p\in S\), by reduction of a fixed nonzero coefficient
of the series derivative. It is a separable self-map of
the projective line whose inverse image of the punctures
is contained in the punctures. Riemann--Hurwitz again
forces degree one, since the different exponent at each
point is at least the ramification index minus one.
The stabiliser of the punctures remains trivial outside
finitely many primes. Indeed, keep the points distinct
after reduction in a splitting field. For each permutation
other than the identity the unique transformation taking
three chosen points to their proposed images fails on
some fourth point by Lemma~\ref{lem:perm84}. The failed
equality persists away from finitely many primes, and
there are only finitely many permutations. Thus the
reduced function is \(T\) for infinitely many primes.
Coefficient comparison gives \(t=\alpha+Z\) in the series.

Now apply Lemma~\ref{lem:sparse84} to the series for
\(X,Y\) with \(H(Z)=F(\alpha+Z)\). The resulting
rational functions in \(T\) are units on the punctured
line over \(\overline{\Q}\). At every sufficiently large
\(p\in S\) they agree, after residue field extension,
with the given functions modulo \(p\), by equality of
expansions at \(\bar\alpha\). Hence
\(Y(0)=1\) in the \(T\)-coordinate and
\eqref{eq:read84} holds in characteristic zero.
Indeed the constant of \(Y\) and each of the first
\(N\) coefficients of that congruence at \(T=0\) can
be checked after reduction at infinitely many odd primes,
since \(F(0)=2\). This transfer is needed because the
original expansions were taken at \(\alpha\).

Lemma~\ref{lem:units84} and the recovery formulas in
Theorem~\ref{th:regular84} now give an \(R\)-point.
It has the specified series by the equation, hence agrees
modulo every \(\Phi^n\). At \emph{every} \(p\in S\)
the difference of each coordinate from the given one
there belongs to
\(\bigcap_{n\ge1}\bar\Phi^n\mathbb F_p[T,1/F]=0\),
since \(\bar\Phi\) is nonconstant and coprime to \(\bar F\).
This also covers the prime two. Injectivity already
follows from expansion at \(\alpha\).
\end{proof}

For example, one may take the least prime exceeding
\(2^{2^j}\) for each positive \(j\) and keep any infinite
subcollection. For a negative input even the entire
sequence of powers of \(\Phi\), together with any finite
selection of these primes, admits a compatible family.
No family survives any infinite selection.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}